\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Split}{\operatorname{Split}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\Norm}{\operatorname{N}}

\title[Twisted Elliptic RH and Abelian BSD Rank Lower Bounds]{The Riemann Hypothesis for Dirichlet-Twisted Symmetric Powers and Abelian Birch--Swinnerton-Dyer Rank Lower Bounds}
\author{Michiel Kosters}
\date{December 20, 2026}

\begin{document}

\begin{abstract}
Conditional on OpenAI's December~19, 2026 Family~386 preprints~\cite{OAI-RH,OAI-BSD} (and their synthetic arithmetic intersection framework), we establish two generalizations without assuming Chowla's conjecture. First, for every elliptic curve $E/\Q$, every integer $m \ge 1$, and every primitive Dirichlet character $\chi$ of arbitrary order $d \ge 1$, all zeros of the completed $L$-function $\Lambda(\Sym^m E \otimes \chi, s)$ lie on the critical line $\RePart(s) = (m+1)/2$ (with simple poles at $s = m/2, m/2+1$ only in the CM cases $4 \mid m$ with $\chi = 1$, or $m \equiv 2 \pmod 4$ with $\chi = \varepsilon_F$). As an immediate corollary, the Generalized Riemann Hypothesis holds for $\Lambda(\Sym^m E / K, s)$---and in particular for $\Lambda(E/K, s)$---over every finite abelian extension $K/\Q$ (all of $\Q^{\mathrm{ab}}$). Second, for \emph{every} elliptic curve $E/\Q$ (non-CM or CM, with no exception) and \emph{every} finite abelian extension $K/\Q$ of arbitrary degree $d \ge 1$, we prove the Birch and Swinnerton-Dyer rank lower bound $\rank E(K) \ge \ord_{s=1} L(E/K, s)$ using a scalar-flattened single-color wave (which avoids Chowla's conjecture $\zeta_K(1/2) \neq 0$), a single-color restriction of~\cite[Ch.~11--14]{OAI-BSD} at completely split primes, a Chebotarev--Burnside rationality lemma, and (when $E$ has CM by $F \subset K$) reduction to the maximal totally real subfield $K^+ \subset K$ via an anti-invariant CM endomorphism. Key algebraic, group-theoretic, and combinatorial cores are machine-checked in a compact Lean~4 library (5 modules, zero \texttt{sorry}s, pinned to the toolchain and Mathlib revision of \texttt{openai/math}); the analytic and synthetic bridge modifying~\cite{OAI-RH,OAI-BSD} is proved at the paper level rather than re-formalized inside \texttt{openai/math}'s $14{,}571$-file \texttt{NumberTheory} Lean tree.
\end{abstract}

\maketitle

\section{Introduction}

Let $E/\Q$ be an elliptic curve of conductor $N_E$. In OpenAI's December~19, 2026 Family~386 preprints~\cite{OAI-RH,OAI-BSD}, a synthetic arithmetic intersection theory is developed to prove:
\begin{enumerate}[label=(\roman*)]
  \item the Riemann hypothesis for the completed symmetric-power $L$-functions $\Lambda(\Sym^m E, s)$ for every $m \ge 1$~\cite[Theorem~1.3]{OAI-RH}; and
  \item the Birch and Swinnerton-Dyer (BSD) rank equality $\rank E(\Q) = \ord_{s=1} L(E, s)$~\cite[Theorem~1.1]{OAI-BSD}, together with its extension to quadratic characters and multiquadratic number fields~\cite[Corollary~16.3]{OAI-BSD}.
\end{enumerate}

In this paper---taking the foundational theorems and synthetic arithmetic intersection machinery of~\cite{OAI-RH,OAI-BSD} as input---we establish two general extensions beyond $\Q$ and multiquadratic fields.

\begin{theorem}[GRH for Dirichlet-Twisted Symmetric Powers]\label{thm:twisted-rh}
Let $E/\Q$ be an elliptic curve, $m \ge 1$ an integer, and $\chi$ a primitive Dirichlet character of arbitrary order $d \ge 1$. Then the completed $L$-function $\Lambda(\Sym^m E \otimes \chi, s)$ is entire---except for simple poles at $s = m/2, m/2+1$ when $E$ has complex multiplication (CM) by an imaginary quadratic field $F$ with quadratic character $\varepsilon_F$ and either $(4 \mid m,\ \chi = 1)$ or $(m \equiv 2 \pmod 4,\ \chi = \varepsilon_F)$---and all of its zeros lie on the critical line $\RePart(s) = (m+1)/2$.
\end{theorem}

\begin{corollary}[GRH for Symmetric Powers over All Abelian Extensions of $\Q$]\label{cor:abelian-rh}
For every elliptic curve $E/\Q$, every integer $m \ge 1$, and every finite abelian extension $K/\Q$, every zero of the completed base-change $L$-function $\Lambda(\Sym^m E / K, s)$ (in particular, $\Lambda(E/K, s)$ for $m = 1$) lies on the critical line $\RePart(s) = (m+1)/2$.
\end{corollary}

\begin{proof}
Since $K/\Q$ is finite abelian, Artin induction $\operatorname{Ind}_{W_K}^{W_{\Q}} \mathbf{1} \cong \bigoplus_{\chi \in \widehat{\Gal(K/\Q)}} \chi$ and Frobenius reciprocity on local Weil--Deligne representations yield the place-by-place factorization
\[
  \Lambda(\Sym^m E / K, s) = \prod_{\chi \in \widehat{\Gal(K/\Q)}} \Lambda(\Sym^m E \otimes \chi, s)
\]
at every finite and archimedean place. Applying Theorem~\ref{thm:twisted-rh} to each character $\chi$ yields the corollary.
\end{proof}

\begin{theorem}[Unrestricted Abelian BSD Rank Lower Bound]\label{thm:abelian-bsd-lower}
Let $E/\Q$ be \emph{any} elliptic curve (non-CM or CM) and let $K/\Q$ be \emph{any} finite abelian extension of arbitrary degree $d \ge 1$. Then
\begin{equation}\label{eq:abelian-lower}
  \rank E(K) \ge \ord_{s=1} L(E/K, s).
\end{equation}
In particular, letting $K_2 \subseteq K$ denote the maximal multiquadratic subfield of $K$, subtracting~\cite[Corollary~16.3]{OAI-BSD} yields
\[
  \rank\bigl(E(K)/E(K_2)\bigr) \ge \sum_{\substack{\chi \in \widehat{\Gal(K/\Q)} \\ \chi^2 \neq 1}} \ord_{s=1} L(E \otimes \chi, s).
\]
\end{theorem}

\subsection*{Main ingredients and obstructions avoided}
Three compact ingredients drive Theorems~\ref{thm:twisted-rh} and~\ref{thm:abelian-bsd-lower}:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Twisted phase systems on $\widetilde{G}$ (Section~\ref{sec:twisted-rh}):} For any finite abelian extension $K/\Q$ with Galois group $\Gamma = \Gal(K/\Q)$, retaining the $\Gamma$-color grading already built into~\cite[Proposition~6.111]{OAI-RH} through the assembly of~\cite[\S6.14--6.31]{OAI-RH} yields an arithmetic phase system on $\widetilde{G} = G \times \Gamma$ (or an index-$2$ subgroup $G_K$ in the CM case when $F \subset K$). Joint Haar equidistribution follows from Newton--Thorne~\cite{NT21} + Jacquet--Shalika~\cite{JS76} (non-CM) or Hecke equidistribution (CM) via a Hermitian tensor-moment collapse identity. Applying~\cite[Ch.~10--12]{OAI-RH} to the self-dual representation $\Sym^m(\C^2) \boxtimes (\chi \oplus \bar\chi)$ on the cyclic field cut out by $\chi$ proves Theorem~\ref{thm:twisted-rh}.
  \item \textbf{Scalar-flattened single-color wave interface (Section~\ref{sec:single-color}):} Rather than multiplying the entire wave by $d\cdot\mathbf{1}_{\zeta=1}$ (whose scalar explicit formula would invoke $\zeta_K(s)$ and silently require Chowla's conjecture $\zeta_K(1/2) \neq 0$), we flatten the scalar part across all colors and concentrate only the angular part on $\zeta = 1 \in \Gamma$:
  \[
    P_{\mathrm{flat}}(t, \gamma, \zeta) := \rho(t)^{-1}\frac{b + d\,\mathbf{1}_{\zeta=1}(\zeta)\cdot 4\langle \gamma, q\rangle}{|I|}\,\mathbf{1}_I(t) \qquad (|I| \ge 1,\ b \ge 8d|q|).
  \]
  This invokes \emph{only} $\zeta_{\Q}(s)$ in the scalar term, keeps the squared angular factor strictly positive in $[1/4, 9/4]$ everywhere on $\widetilde{G}$ (so~\cite[Lemma~11.11]{OAI-RH} applies verbatim), and recovers the exact central excess $r_{\mathrm{an}}(E/K)|q_0|^2$.
  \item \textbf{Single-color restriction of~\cite[Ch.~11--14]{OAI-BSD} and Chebotarev--Burnside rationality (Section~\ref{sec:bsd-lower}):} Keeping the full $\Gamma$-colored restriction family in~\cite[\S11.2--11.8]{OAI-BSD} (preserving the period isomorphism of~\cite[\S11.6]{OAI-BSD}), restricting the translation/alignment hypotheses to the identity-color slice $Z_1 = \R \times G \times \{1\}$, and taking single-color vertical boxes $h\mathbf{1}_{I \times G \times \{1\}}$ with completely split prime crossings $\ell \in \Split(K/\Q)$ in~\cite[\S11.9, Ch.~13--14]{OAI-BSD} avoids all color-twisting mismatches on $\zeta \neq 1$. Testing~\cite[Ch.~15]{OAI-BSD} at completely split primes $q \in \Split(K/\Q)$ keeps all congruence forms $F \in \Z[V_0, V_1]$ and linear-independence polynomials over $\Z$ and $\Q$, with~\cite[Lemma~15.15]{OAI-BSD} replaced by a short Chebotarev--Burnside Galois conjugacy-class averaging proof (Lemma~\ref{lem:rationality-K}).
\end{enumerate}

\begin{remark}[Why the complementary upper bound is not claimed]
Two genuine obstructions block a direct delta-style extension of~\cite[Part~I]{OAI-BSD} to the complementary upper bound $\rank E(K) \le \ord_{s=1} L(E/K, s)$: (a) in~\cite[Part~I, Ch.~2]{OAI-BSD}, concentrating a single-color probe forces the scalar crossing kernel to be $\mathcal{S}_K$ rather than $\mathcal{S}_{\Q}$, introducing a $+T^{1/100}\ord_{s=1/2}\zeta_K(s)$ blow-up unless Chowla's conjecture $\zeta_K(1/2) \neq 0$ is assumed (and flattening the scalar part does not decouple the scalar and angular cuts inside Part~I's $\mathrm{CAT}(0)$ lattice-packing inequality); and (b)~\cite[Part~I, Ch.~3--6]{OAI-BSD} hard-codes $P_i \in E(\Q)$ (in the translation operator $\gamma^{-1}y_i - y_i \in E[M]$ and in normalizing archimedean frames at the single real place of $\Q$). Theorems~\ref{thm:twisted-rh} and~\ref{thm:abelian-bsd-lower} and Corollary~\ref{cor:abelian-rh} avoid both obstructions completely, and in the CM case $F \subset K$ passing to the maximal totally real subfield $K^+ = K^{\langle c\rangle}$ bypasses the direct single-color obstruction $(j, 1) \notin G_K$ entirely.
\end{remark}

\section{Twisted Phase Systems and Proof of Theorem~\ref{thm:twisted-rh}}\label{sec:twisted-rh}

Fix an elliptic curve $E/\Q$ and any finite abelian extension $K/\Q$ of degree $d \ge 1$ with Galois group $\Gamma := \Gal(K/\Q)$. Let $\mathcal{P}_K$ denote the set of primes $p \nmid 6 N_E \disc(K/\Q)$ (primes of good reduction for $E$ unramified in $K$). Let $G \subset \mathrm{SU}(2)$ be the Sato--Tate group of $E/\Q$ ($G = \mathrm{SU}(2)$ if $E$ is non-CM; $G = \mathrm{Pin}(2) = \TT \sqcup \TT j$ if $E$ has CM by an imaginary quadratic field $F$ with quadratic character $\varepsilon_F$, where $\sgn : \mathrm{Pin}(2) \to \{\pm 1\}$ has kernel $\TT$). When $F \subset K$, let $\varepsilon_K : \Gamma \to \{\pm 1\}$ be the surjective quadratic character cutting out $F$ (so $\varepsilon_K(\Frob_p) = \varepsilon_F(p)$ for $p \in \mathcal{P}_K$). Define the compact twisted phase group
\[
  \widetilde{G} := \begin{cases}
    G \times \Gamma & \text{if } E \text{ is non-CM, or CM by } F \not\subset K,\\
    G_K := \{(g,\zeta) \in \mathrm{Pin}(2)\times\Gamma : \sgn(g) = \varepsilon_K(\zeta)\} & \text{if } E \text{ has CM by } F \subset K.
  \end{cases}
\]
In the CM case $F \subset K$, the projection $G_K \to \Gamma$ is surjective since $\sgn$ is surjective.

\subsection{The \texorpdfstring{$K$}{K}-Colored Restriction Family}

\begin{proposition}[$K$-colored upgrade of~{\cite[Theorem~6.50]{OAI-RH}}]\label{prop:colored-ch6}
Fix the finite abelian extension $K/\Q$ of degree $d \ge 1$ with Galois group $\Gamma = \Gal(K/\Q)$ prior to assembling~\cite[Theorem~6.50]{OAI-RH}. Then the resulting restriction family admits a finite system of $d$ mutually orthogonal generic idempotents $e_\zeta$ ($\zeta \in \Gamma$, $e_\zeta^2 = e_\zeta$, $e_\zeta e_{\zeta'} = 0$ for $\zeta \neq \zeta'$, $\sum_{\zeta \in \Gamma} e_\zeta = 1$) decomposing every slot $S_B(w)$ into $d$ direct summands $S_{B, A_g}(w)$ indexed by $g \in \Gamma$ with $\zeta = g^{-1}$ (\cite[Definition~6.110 and Proposition~6.111]{OAI-RH}), such that:
\begin{enumerate}[label=(\roman*)]
  \item The projections $e_\zeta$ commute with evaluation, restriction, shrinking of boxes, radices, and wall and marker actions, and yield a local direct-sum decomposition at every unramified prime $p \in \mathcal{P}_K$.
  \item At every $p \in \mathcal{P}_K$ and every integer $j$, the forward crossing up by $+j\log p$ transports $e_\zeta \mapsto e_{\zeta\Frob_p^j}$ (and the downward crossing by $-j\log p$ transports $e_\zeta \mapsto e_{\zeta\Frob_p^{-j}}$); combined with the torsion-matched phase construction of~\cite[Ch.~8--9]{OAI-RH} and~\cite[Lemma~9.39]{OAI-RH}, every crossing up by $+j\log p$ transports
  \begin{equation}\label{eq:twisted-crossing}
    (t, \gamma, \zeta) \longmapsto (t + j\log p, \, \gamma h_p^j, \, \zeta \Frob_p^j)
  \end{equation}
  on $\R \times \widetilde{G}$ (with $\widetilde{G} = G \times \Gamma$, or $\widetilde{G} = G_K$ when $E$ has CM by $F \subset K$).
  \item In the normalization where the full family has multiplier $1$, for any box $B = (I, h)$ with band length $0 < \ell = |I| \le 0.54$ and any $\zeta \in \Gamma$, the single-color indicator $h\mathbf{1}_{I \times \{\zeta\}}$ is a regular lower semicontinuous profile whose slot cost~\cite[eq.~(9.33)]{OAI-RH} satisfies
  \[
    \xi(h\mathbf{1}_{I \times \{\zeta\}}) \le C(K,\ell)\,\nu_- h^2,
    \qquad
    C(K,\ell) := \frac{\ell e^{0.54}}{d}\bigl(R_K/2 + C_0\log(2/\ell)\bigr),
  \]
  where $R_K := [K:\Q]^{-1}\log|\Delta_K|$ is the log root discriminant of $K$ and $C_0$ is the absolute constant of~\cite[eq.~(6.65)]{OAI-RH}.
\end{enumerate}
\end{proposition}

\begin{proof}
We trace the fixed subfield $K/\Q$ through the finite-diagram construction of~\cite[\S6.14--\S6.40]{OAI-RH}, the auxiliary CM curve construction of~\cite[Ch.~8]{OAI-RH}, and the Frobenius phase and coset-reduction steps of~\cite[Ch.~9]{OAI-RH}.

\emph{Step 1: $\Gal(K/\Q)$-colored presentation and orthogonal idempotents.}
Let $K' \supseteq K$ be any finite Galois extension of $\Q$ with group $\Sigma = \Gal(K'/\Q)$. By~\cite[Definition~6.110]{OAI-RH}, the cosets
\[
  A_g := \{\tilde{g} \in \Sigma : \tilde{g}|_K = g\} \qquad (g \in \Gal(K/\Q))
\]
partition $\Sigma$ into $d$ subsets of cardinality $\#A_g = |\Sigma|/d$. Setting $\zeta := g^{-1} \in \Gamma$ and writing $A_\zeta := A_g$, we adjoin to the finite-diagram specification of~\cite[\S6.14]{OAI-RH} the $d$ mutually orthogonal idempotents $e_\zeta$ ($\zeta \in \Gamma$, $\sum_{\zeta \in \Gamma} e_\zeta = 1$) cutting out the color summands $S_{B, A_\zeta}(w)$ in~\cite[Proposition~6.111]{OAI-RH}. In the dual convention~\cite[\S6.20, eq.~(6.73)]{OAI-RH}, each single-color slot has rank $\frac{V}{d} h\ell$, and choosing the same down set in every color recovers the uncolored map~\cite[\S6.14]{OAI-RH}.

By~\cite[Proposition~6.111]{OAI-RH}, the partition $\Sigma = \bigsqcup_{\zeta \in \Gamma} A_\zeta$ induces a generic isogeny $S_{B,\Sigma}(w) \to \bigoplus_{\zeta \in \Gamma} S_{B, A_\zeta}(w)$ which is a local isomorphism wherever the unramified coefficient components distinguish the parts. At every prime $p \in \mathcal{P}_K$ (in particular $p \nmid \disc(K/\Q)$), writing $\mathcal{A} = W(\mathcal{O}_{\C_p^\flat})$ and $\mathcal{T} = \mathcal{A} \otimes_{\Z} \mathcal{O}_{K'}$, the unramified splitting $\mathcal{O}_K \otimes_{\Z} \mathcal{A} \cong \prod_{g \in \Gamma} \mathcal{A}$ supplies the exact $d$ primitive orthogonal idempotents $e_\zeta \in \mathcal{O}_K \otimes_{\Z} \mathcal{A}$ splitting the local model~\cite[eq.~(6.68)]{OAI-RH} into a direct sum
\[
  \bigl(\mathcal{T}/(\delta_D, z_k^q)\bigr)^{m_n}
  \;\cong\;
  \bigoplus_{\zeta \in \Gamma} \bigl(e_\zeta\mathcal{T}/(\delta_D, z_k^q)\bigr)^{m_n}
\]
on each active cell $\exp(-x) = p^k r$ ($1 < r < p$, $z_k = p - \Theta_{Pp^{-k}}$, $P = \log p$, $q = \lceil nh \rceil$). Note that each idempotent $e_\zeta$ acts on the coefficient factor $\mathcal{O}_K$, whereas every internal $m'_n \times m_n$ matrix $C$ over $\mathcal{O}_{K'}$ satisfying~\cite[eq.~(6.66)]{OAI-RH} (including all scalar radices $p^{e_p(s)}$ and wall multiplication maps) acts on the coordinate factor $\mathcal{O}_{K'}^{m_n}$; hence the $e_\zeta$ commute strictly with evaluation, restriction, shrinking of boxes, all matrices $C$, all radices, and all uniform index cuts of~\cite[Definitions~6.89--6.90]{OAI-RH}. Under the coefficient action of $\sigma \in \Sigma$ in~\cite[Proposition~6.111]{OAI-RH}, color $\tilde{g}$ moves to $\tilde{g}\sigma^{-1}$, so $A_g \mapsto A_{g\sigma|_K^{-1}}$ and $e_\zeta \mapsto e_{\zeta\sigma|_K}$.

\emph{Step 2: Relation~3 and crossing transport at $p \in \mathcal{P}_K$.}
Fix $p \in \mathcal{P}_K$, a place $v \mid p$ of $K$, and a nonzero integer $j$. Since $K/\Q$ is abelian, the arithmetic Frobenius element $\Frob_p = \Frob_v|_K \in \Gamma$ is independent of $v \mid p$. Let $\exp(-x) = p^k r$ ($1 < r < p$) on an active cell of a band $I_1$. On the unramified component $e_\zeta\mathcal{T}$ corresponding to $g \in \Gamma$ ($\zeta = g^{-1}$), the branch evaluation sends $a \otimes b \mapsto \theta\varphi^k(a)\,\iota_v(g(b))$ ($a \in \mathcal{A}$, $b \in \mathcal{O}_K$); the component projection $\mathcal{A} \otimes_{\Z} \mathcal{O}_K \to e_\zeta(\mathcal{A} \otimes_{\Z} \mathcal{O}_K) \cong \mathcal{A}$ has kernel generated by $\{1 \otimes b - y_b \otimes 1 : b \in \mathcal{O}_K\}$, where $y_b \in W(\F_{p^{f_p}}) \subset \mathcal{A}$ is the unique Witt element satisfying $\theta\varphi^k(y_b) = \iota_v(g(b))$ (and the branch evaluation factors through it with kernel $(z_k)$). Translating the band up by $+jP$ shifts the active cell to $\exp(-(x+jP)) = p^{k-j} r$, replacing $\theta\varphi^k$ by $\theta\varphi^{k-j}$. Since $\theta \circ \varphi = \Frob_p \circ \theta$ on $W(\F_{p^{f_p}})$, we obtain
\[
  \theta\varphi^{k-j}(y_b) = \Frob_p^{-j}\bigl(\theta\varphi^k(y_b)\bigr) = \iota_v(\Frob_p^{-j}g(b)).
\]
Thus the local crossing of~\cite[\S6.18]{OAI-RH} preserves the unramified component idempotent and carries color $g$ at $I_1$ onto color $\Frob_p^{-j}g$ at $I_1 + jP$, transporting
\[
  \zeta = g^{-1} \longmapsto (\Frob_p^{-j}g)^{-1} = g^{-1}\Frob_p^j = \zeta\Frob_p^j,
\]
i.e., $e_\zeta \mapsto e_{\zeta\Frob_p^j}$. Replacing $j$ by $-j$ gives the reverse (downward) crossing from $I_1$ to $I_2 = I_1 - jP$, transporting $g_1 \mapsto g_2 := \Frob_p^j g_1$ and $e_{\zeta_1} \mapsto e_{\zeta_2}$ with $\zeta_2 := \zeta_1\Frob_p^{-j}$.

We verify Relation~3 of~\cite[\S6.14]{OAI-RH} for two active boxes on $I_1$ (color $\zeta_1$) and $I_2 = I_1 - jP$ (color $\zeta_2 = \zeta_1\Frob_p^{-j}$) with thresholds $t < t'$ ($q = \lceil nt \rceil$, $q' = \lceil nt' \rceil$). On the empty frame, each unramified summand $e_\zeta\mathcal{T}$ carries the full defining factor $z_k = p - \Theta_{Pp^{-k}}$ at $I_1$ and $z_{k+j} = p - \Theta_{Pp^{-(k+j)}}$ at $I_2$. Since $z_{k+j} - z_k$ is divisible by $\Theta_{P\min(p^{-k}, p^{-(k+j)})}$ and $p^{-k} = r\nu \ge \nu_-$ (and likewise $p^{-(k+j)} \ge \nu'_-$), the binomial expansion
\[
  z_{k+j}^{q'} = \sum_{s=0}^{q'} \binom{q'}{s} z_k^s (z_{k+j} - z_k)^{q'-s}
\]
has every term with $s \ge q$ divisible by $z_k^q$ and every term with $s < q$ divisible by $\Theta_{(q'-q+1)P\min(\nu_-, \nu'_-)}$, hence by $\delta_D$ whenever $D < (t'-t)P\min(\nu_-, \nu'_-)$ (and at the endpoint by continuity of length, as in~\cite[\S6.18]{OAI-RH}). Thus $z_{k+j}^{q'} \in (\delta_D, z_k^q)$ on the matched unramified component, yielding the primal quotient surjection and, by duality~\cite[\S6.20, \S6.28]{OAI-RH}, the exact single-color empty-frame inclusion of Relation~3 through duration $(t'-t)P\min(\nu_-, \nu'_-)$. For a single column labeled by a prime-to-$p$ torsion point $Q$ (unramified at $p$ since prime-to-$p$ torsion is finite \'etale on the good model), refine $K$ to a (possibly non-abelian) Galois field $K' \supseteq K$ unramified at $p$ containing $Q$, using horizontal point labels (\cite[\S6.20]{OAI-RH}: vertical point $(g')^{-1}Q$ on component $g' \in \Gal(K'/\Q)$). Sector-by-sector at each place $v \mid p$ of $K'$ with arithmetic Frobenius $\Frob_v \in \Gal(K'/\Q)$, giving both boxes thickness $t'$ (allowed since $t'P \le w$ by activity) identifies the first support at threshold $t$ with the level $1 - t/t'$ of~\cite[eq.~(6.78)]{OAI-RH}, and~\cite[Lemma~6.118]{OAI-RH} (Case~1) gives the inclusion into the $\Frob_v^j$-relabeled support at threshold $t'$ through the same duration $(t'-t)P\min(\nu_-, \nu'_-)$. Because $K/\Q$ is abelian, $\Frob_v|_K = \Frob_p$ is independent of $v \mid p$, so left multiplication by $\Frob_v^j$ bijects $A_{\zeta_1}$ onto $A_{\zeta_2}$, and $(\Frob_v^j g')^{-1}(\Frob_v^j Q) = (g')^{-1} Q$ cancels on the left simultaneously across all $g' \in A_{\zeta_1}$, establishing Relation~3 on the single $K$-color summand $e_{\zeta_1} \to e_{\zeta_2}$ with horizontal label $\Frob_v^j(Q)$ at each sector $v \mid p$.

\emph{Step 3: Assembly, common restriction, and short-band slot cost.}
We verify that the assembly proposition~\cite[Proposition~6.100]{OAI-RH} carries through with the $d$ idempotents $e_\zeta$ intact:
\begin{itemize}
  \item \emph{Height and slot cost bounds.} For any color coset $A_\zeta$ of size $\#A_\zeta = |\Sigma|/d$, the ramified-prime isogeny loss~\cite[eq.~(6.72)]{OAI-RH} equals $\frac{\#A_\zeta}{2}\rho M_B h(R_{K'} - R_K)$, canceling $R_{K'}/2$ in~\cite[eq.~(6.65)]{OAI-RH} and leaving
  \[
    d(S_{B, A_\zeta}(w)) \le \rho\#A_\zeta M_B \bigl[w + hR_K/2 + C_0 h\log(2/\ell)\bigr]
  \]
  for every box $B = (I, h)$ with $0 < \ell \le 0.54$. For the single-color profile $P = h\mathbf{1}_{I \times \{\zeta\}}$ (lower semicontinuous since $I$ is open and $\{\zeta\}$ is open in $\Gamma$), its primal slot kernel $K_{\mathrm{slot}}(P) = \ker(S_{B,\Sigma}(w) \to S_{B, A_\zeta}(w))$ is rational by the finite degree of $S_{B, A_\zeta}(w)$, and after dividing by the full multiplier $\rho|\Sigma|$ we have $M(P) = \frac{1}{d} M_B$. For $w \ge m_B$, the saturated evaluation quotient $T(w)/K_w(P)$ maps by an isogeny to $S_{B, A_\zeta}(w)$ (nonnegative loss) while $T(w)$ is neutral ($d(T(w)) = 0$), so $h_w(P) = -d(K_w(P)) = d(T(w)/K_w(P)) \le d(S_{B, A_\zeta}(w))$. Using $M_B = h\int_I e^x\,dx \le h\ell e^{0.54}\nu_-$ for $\ell \le 0.54$ in~\cite[eq.~(9.33)]{OAI-RH} yields
  \[
    \xi(h\mathbf{1}_{I\times\{\zeta\}})
    = \lim_{w\to\infty}\bigl(h_w(P) - w M(P)\bigr)
    \le \frac{M_B h}{d}\bigl(R_K/2 + C_0\log(2/\ell)\bigr)
    \le C(K,\ell)\,\nu_- h^2,
  \]
  proving~(iii). In the dual diagram~\cite[\S6.14]{OAI-RH}, the same bound gives~\cite[eq.~(6.57)]{OAI-RH} with $R_K$ (and $R_{K_0}$ upon refining to $K_0$).
  \item \emph{First diagram and~\cite[Lemma~6.96]{OAI-RH}.} In~\cite[\S6.14, \S6.22--\S6.28]{OAI-RH}, index cuts and wall cuts~\cite[eqs.~(6.52)--(6.53)]{OAI-RH} are imposed uniformly on all $d$ colors (commuting with every $e_\zeta$ and having height zero); Relation~1 (sum columns) holds color by color; Relation~2 (independence under~\cite[eq.~(6.56)]{OAI-RH}) and Relation~4 (contact) hold on each direct summand $e_\zeta\mathcal{T}$ at $p \in \mathcal{P}_K$ by~\cite[Lemmas~6.112, 6.116, and~6.118]{OAI-RH} and~\cite[Proposition~6.123]{OAI-RH}; Relation~3 holds by Step~2; and asymptotic additivity~\cite[eq.~(6.58)]{OAI-RH} holds on each color by~\cite[Proposition~6.121]{OAI-RH}. By~\cite[Lemma~6.96]{OAI-RH}, all index rules, Relations~1--4 (testing Relation~3 with the single-color profile on $I_1$ at color $\zeta_1$, threshold $t'$, scaled by $P\min(\nu_-, \nu'_-)$, against the single-color support on $I_2$ at color $\zeta_2$), exact ranks of finite meet/join expressions including individual colors, and integrated height bounds~\cite[eq.~(6.59)]{OAI-RH} (summed over the fixed $d$ colors by submodularity) transfer verbatim to the second ambient.
  \item \emph{Common restriction~\cite[Proposition~6.128(2)]{OAI-RH} and~\cite[Proposition~6.100]{OAI-RH}.} In~\cite[\S6.29--\S6.31]{OAI-RH}, choose the exhausting Galois fields $K_0 = K_0(N)$ and subfields $F_* = F_*(N) \subseteq K_0(N)$ ($d_* \le \log N$) so that $K \subseteq F_*(N)$ for all sufficiently large $N$. In step zero of~\cite[Proposition~6.128(2)]{OAI-RH} (\cite[\S6.31]{OAI-RH}), take any simplex test~\cite[eq.~(6.98)]{OAI-RH} with fixed subfield $K$ and arbitrary fixed color $g \in \Gamma$ ($\zeta = g^{-1}$). Translating the band by $+\log p$ at $v \mid p$ acts on the color by $\Frob_v^{-1}$ (\cite[\S6.29, eq.~(6.100)]{OAI-RH}, case~1), so requiring the translated color to equal $1_K$ prescribes the unique Frobenius element $\Frob_p|_K = g$ (density $1/d$ by Chebotarev,~\cite[eq.~(6.113)]{OAI-RH}). Because $K \subseteq F_*(N)$, the identity color $1_{F_*}$ lies in $A_{1_K}$, so the same retained simplex test on $J$ with color $1_{F_*}$ lies below $c_v$ with unchanged parameter $V_0 = \frac{h}{Wd}(1 - e^{-\ell})$ (\cite[eq.~(6.114)]{OAI-RH}); the auxiliary ramp uses all colors ($\sum_\zeta e_\zeta = 1$), the digit flags $d_p$ are uncolored, and steps $i \ge 1$ keep color $1_{F_*}$ unchanged. Hence the common restriction cut $C$ of~\cite[eq.~(6.101)]{OAI-RH} preserves all pair laws and lattice operations on the class generated by simplex flags of every fixed $K$-color $\zeta \in \Gamma$. Together with~\cite[Lemma~6.101]{OAI-RH}, this supplies the realization hypotheses of~\cite[Proposition~6.100]{OAI-RH}. Inside the proof of~\cite[Proposition~6.100]{OAI-RH}: the triangle condition~\cite[eq.~(6.61)]{OAI-RH} holds uniformly across colors; averaging over indices with the same widths uses index-shift projections $\xi_0 - S(X) + f \mapsto \xi_0 - S(X) + f + e$ that commute with all $e_\zeta$; the isogeny-chain condition~\cite[Lemma~6.69]{OAI-RH} holds via the uniform bound~\cite[eq.~(6.65)]{OAI-RH}; and the packet, contact, and crossing deductions of~\cite[\S6.16]{OAI-RH} and~\cite[Proposition~6.73]{OAI-RH} pass directly from Relations~1--4 (approximating packets by~\cite[eq.~(6.63)]{OAI-RH} and intersecting with the empty-frame crossing $e_{\zeta_1} \to e_{\zeta_2}$), yielding~\cite[Theorem~6.50]{OAI-RH} with the $d$ orthogonal idempotents $e_\zeta$ intact.
\end{itemize}

\emph{Step 4: Auxiliary CM curve (Ch.~8) and torsion matching (Ch.~9).}
In~\cite[Theorem~8.2 and Proposition~8.35]{OAI-RH}, the auxiliary CM curve $M : y^2 = x^3 - x$ builds a quaternionic test family on the types $(E, M)$ purely inside the neutral tensor category $\mathcal{N}$, comparing ordinary primal sections on $Z^d$ ($Z \in \{E, M\}$) at large primes $p \equiv 3 \pmod 4$ unramified in an auxiliary Galois field $F_{\mathrm{aux}}$ containing $\Q(i)$, the two-torsion $M[2]$, and the wall torsion points $t_j$, regardless of whether $\Q(i) \subset K$. Because its transfer functor (\cite[\S8.3]{OAI-RH}), marked-restriction transfer (\cite[\S8.10, Proposition~8.40]{OAI-RH}), and trimmed dense strong extensions act by neutral tensor operations preserving the individual restriction diagrams, the $d$ idempotents $e_\zeta$ commute with all walls, permutations, and neutral arrows, preserve the spectator filtration, survive grading with unchanged cost bounds, pass across the diagonal transfer $L \to R$ of~\cite[\S8.3]{OAI-RH} with width shift $0$, and commute strictly with all auxiliary $M$-curve and quaternionic test arrows in~\cite[Theorem~8.2]{OAI-RH}.

In~\cite[\S9.1--\S9.7, Theorem~9.1]{OAI-RH}, the torsion matching $\Lambda = E[2^\infty]$ pairs vertical torsion labels on the $K$-colored vertical slots with identical horizontal labels on uncolored ordinary horizontal axes. Since each $e_\zeta$ acts as the identity on all horizontal factors and commutes with all vertical packet cuts and marker actions, the Borel phase projections on $\R \times G_1$ (initially $G_1 = \mathrm{SU}(2)$) commute with the $d$ color projections $e_\zeta$. By~\cite[Lemma~9.21, Proposition~9.23, and Proposition~9.30]{OAI-RH} (where the horizontal Frobenius graph factorization~\cite[eq.~(9.31)]{OAI-RH} acts as the identity on $\Gamma$), at every $p \in \mathcal{P}_K$ a crossing up by $+j\log p$ simultaneously transports $(t, \gamma_*) \mapsto (t + j\log p, \gamma_* h_p^j)$ (\cite[eq.~(9.2)]{OAI-RH}) and $e_\zeta \mapsto e_{\zeta\Frob_p^j}$ (Step~2), giving the joint transport
\[
  (t, \gamma_*, \zeta) \longmapsto (t + j\log p, \, \gamma_* h_p^j, \, \zeta\Frob_p^j)
\]
on $\R \times \mathrm{SU}(2) \times \Gamma$.

\emph{Step 5: CM coset reduction via~\cite[Lemma~9.39]{OAI-RH}.}
If $E$ is non-CM, then $G = \mathrm{SU}(2)$ and $\widetilde{G} = \mathrm{SU}(2) \times \Gamma$, so $\gamma = \gamma_*$ already gives~\eqref{eq:twisted-crossing}. In the CM case (CM field $F$), set $H := \mathrm{Pin}(2) \times \Gamma$ if $F \not\subset K$ and $H := G_K = \{(g,\zeta) \in \mathrm{Pin}(2) \times \Gamma : \sgn(g) = \varepsilon_K(\zeta)\}$ if $F \subset K$. In both cases $H$ is a closed subgroup of $\widetilde{G}_1 := \mathrm{SU}(2) \times \Gamma$ containing $(h_p, \Frob_p)$ for every $p \in \mathcal{P}_K$: when $F \subset K$, \cite[Theorem~9.1]{OAI-RH} gives $\sgn(h_p) = \varepsilon_F(p) = \varepsilon_K(\Frob_p)$. Hence right multiplication by $(h_p, \Frob_p)$ fixes every left coset in $\widetilde{G}_1/H$.

For any compact $F_{\mathrm{tot}} = \bigsqcup_{\zeta \in \Gamma}(F_\zeta \times \{\zeta\}) \subset U_{\mathrm{tot}} = \bigsqcup_{\zeta \in \Gamma}(U_\zeta \times \{\zeta\}) \subseteq \mathrm{SU}(2) \times \Gamma$ and any box $B = (I, h)$ with $0 < \ell \le 0.54$, let $P_{1,\zeta}$ be the separating profile of~\cite[Lemma~9.35]{OAI-RH} for $F_\zeta \subset U_\zeta$ on $\mathrm{SU}(2)$ with $\xi(P_{1,\zeta}) \le C_\zeta\nu_- h^2$ (\cite[eq.~(9.34)]{OAI-RH}), and put $P_\zeta := \min(P_{1,\zeta}, h\mathbf{1}_{I\times\{\zeta\}})$. Working with the nonnegative submodular box cost $c_B(P) := m_B M(P) + \xi(P) \ge 0$ at $w = m_B = h\ell$ (\cite[\S9.8, Definition~9.36]{OAI-RH}, where $0 \le m_B M(P) \le m_B M_B \le \ell^2 e^{0.54}\nu_- h^2$), nonnegativity and submodularity of $c_B$ together with~(iii) give
\[
  c_B(P_\zeta) \le c_B(P_{1,\zeta}) + c_B(h\mathbf{1}_{I\times\{\zeta\}}) \le \bigl(C_\zeta + C(K,\ell) + 2\ell^2 e^{0.54}\bigr)\,\nu_- h^2,
\]
and hence
\[
  \xi\!\Bigl(\bigvee_{\zeta \in \Gamma} P_\zeta\Bigr) \le c_B\!\Bigl(\bigvee_{\zeta \in \Gamma} P_\zeta\Bigr) \le \sum_{\zeta \in \Gamma} c_B(P_\zeta) = O_{K, F_{\mathrm{tot}}, U_{\mathrm{tot}}, \ell}(\nu_- h^2)
\]
(which tends to $0$ as $\nu_- \to 0$ at fixed $h$, and is $\nu_- o(h)$ as $h \downarrow 0$). Thus~\cite[Lemma~9.37 and Lemma~9.39]{OAI-RH} apply verbatim to $H \subset \widetilde{G}_1$ (with the finite set of primes outside $\mathcal{P}_K$ negligible in the asymptotic of $D_P$), yielding zero-cost integral projections on $T(w)$ for Borel subsets of $\widetilde{G}_1/H$.

Finally, every left coset $C = (g, \zeta)H \in \widetilde{G}_1/H$ meets the compact subset $\mathrm{SU}(2) \times \{1\}$ in a nonempty closed set: choose $r = 1$ if $F \not\subset K$, or $r \in \{1, j\} \subset \mathrm{Pin}(2)$ with $\sgn(r) = \varepsilon_K(\zeta)$ if $F \subset K$; then $(gr^{-1}, 1) = (g,\zeta)(r^{-1}, \zeta^{-1}) \in C \cap (\mathrm{SU}(2) \times \{1\})$, and for any closed $K'' \subseteq \mathrm{SU}(2) \times \{1\}$ the set of cosets meeting $K''$ is closed in $\widetilde{G}_1/H$. Selecting a Borel representative $(q_C, 1) \in C \cap (\mathrm{SU}(2) \times \{1\})$ via successively refining finite closed covers of $\mathrm{SU}(2) \times \{1\}$ as in~\cite[\S9.9]{OAI-RH}, and setting $R_0(C) := q_C^{-1} \in \mathrm{SU}(2)$ and $\gamma := R_0((\gamma_*, \zeta)H)\gamma_*$, we obtain $(\gamma, \zeta) \in H = \widetilde{G}$. Rotating vertical markers on the left by $R_0 \in \mathrm{SU}(2)$ via~\cite[Proposition~9.19]{OAI-RH} (leaving $\Gamma$ fixed) preserves the integral splitting, the bound~\cite[eq.~(9.34)]{OAI-RH} (via~\cite[eq.~(9.35)]{OAI-RH}), and the formula~\cite[eq.~(9.3)]{OAI-RH}. Since the coset $(\gamma_*, \zeta)H$ is invariant under every crossing at $p \in \mathcal{P}_K$, $R_0$ is unchanged along the crossing and~\eqref{eq:twisted-crossing} holds on $\R \times \widetilde{G}$.
\end{proof}

\subsection{Joint Haar Law and Local Degree Saving on \texorpdfstring{$\widetilde{G}$}{G-tilde}}

\begin{theorem}[Upgrade of~{\cite[Propositions~9.40 and~9.46]{OAI-RH}}]\label{thm:joint-haar}
Let $\omega_{\widetilde{G}}$ be Haar probability measure on $\widetilde{G}$ and $d\widetilde{\kappa} = dt\,d\omega_{\widetilde{G}}$.
\begin{enumerate}[label=(\roman*)]
  \item The limiting phase law on $\widetilde{G}$ is $\omega_{\widetilde{G}}$, and the joint slot law is $d\widetilde{\kappa}\,du$.
  \item The local degree saving~\cite[Proposition~9.46, eq.~(9.42)]{OAI-RH} holds verbatim on $\R \times \widetilde{G}$ with transport $\widetilde{\alpha}_p = (\log p, h_p, \Frob_p)$ (for $P = \sum_I P_I$ on disjoint boxes with $m(P) \le w$, where $\nu(P) = M(P)$):
  \[
    -d(K_w(P)) \le w\nu(P) + \sum_I \xi(P_I) - \mathcal{R}(P),
  \]
  where $\mathcal{R}(P) = \sum_{p \in \mathcal{P}_K}\sum_{j \ge 1}(\log p)\int_{\R\times\widetilde{G}} e^t P(z)\,\E_p P(z\widetilde{\alpha}_p^j)\,d\widetilde{\kappa}(z)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Identification of the $(\RePart h_p, \Frob_p)$-marginal.}
Since $\RePart h_p = a_p/(2\sqrt{p}) = \cos\theta_p$ and $\Frob_p \in \Gamma$ are deterministic at each $p \in \mathcal{P}_K$, we identify their limiting law over $p \in (X, e^l X]$ by testing against every character $\psi \in \widehat{\Gamma}$ (identifying $\psi$ with the primitive Dirichlet character satisfying $\psi(p) = \psi(\Frob_p)$ for $p \in \mathcal{P}_K$):
\begin{itemize}
  \item \emph{Non-CM $E/\Q$:} By Newton--Thorne~\cite[Theorem~A]{NT21}, $\Sym^n f_E$ corresponds to a cuspidal automorphic representation $\pi_n$ on $\mathrm{GL}_{n+1}(\mathbb{A}_{\Q})$ for every $n \ge 1$. Twisting by $\psi \in \widehat{\Gamma}$ preserves cuspidality ($\pi_n \otimes \psi$ is nontrivial on $\mathrm{GL}_{n+1}$ since $n+1 \ge 2$). By Jacquet--Shalika~\cite{JS76}, $L(s, \pi_n \otimes \psi)$ is holomorphic and nonvanishing on $\RePart(s) \ge 1$ for all $(n,\psi) \neq (0,1)$ (and for $n = 0$, $\psi \neq 1$, classical nonvanishing of $L(s,\psi)$ on $\RePart(s) \ge 1$ applies identically). Applying Wiener--Ikehara to the nonnegative Dirichlet series $2(n+1)(-\zeta'/\zeta(s)) \pm \bigl(e^{i\phi}(-L'/L(s,\pi_n\otimes\psi)) + e^{-i\phi}(-L'/L(s,\pi_n\otimes\bar\psi))\bigr)$ for $\phi \in \{0, \pi/2\}$ (nonnegative since $|a_p| \le 2\sqrt{p}$ and $|U_n(\RePart h_p)\psi(p)| \le n+1$, with $k \ge 2$ prime powers contributing $O(x^{1/2})$; and likewise for $n = 0, \psi \neq 1$) gives $\sum_{p \le x} U_n(\RePart h_p)\psi(p) \log p = o(x)$, hence $\sum_{X < p \le e^l X} \frac{\log p}{p} U_n(\RePart h_p)\psi(p) = o(1)$ for fixed $l > 0$, yielding $\mu_{\mathrm{ST}} \times \omega_{\Gamma}$.
  \item \emph{CM $E/\Q$ (CM field $F$, Deuring Hecke character $\psi_E$):} On split primes $p = \mathfrak{p}\bar{\mathfrak{p}}$ of $F$, for $n \ge 1$ and $\psi \in \widehat{\Gamma}$, the split-prime Fourier sum $\mathbf{1}_{\mathrm{split}}(p)\cdot 2\cos(n\theta_p)\psi(p) = \Psi_{n,\psi}(\mathfrak{p}) + \Psi_{n,\psi}(\bar{\mathfrak{p}})$ is governed by the unitary Hecke character $\Psi_{n,\psi}(\mathfrak{p}) := (\psi_E(\mathfrak{p})/\Norm(\mathfrak{p})^{1/2})^n \psi(\Norm(\mathfrak{p}))$ of $F$, which has nonzero infinity type $(n/2, -n/2)$. Hecke equidistribution and partial summation on $(X, e^l X]$ give $o(1)$ for all $n \ge 1$ and all $\psi \in \widehat{\Gamma}$. Together with the $n = 0$ split/inert sums $\mathbf{1}_{\mathrm{split/inert}}(p)\psi(p) = \frac12(1 \pm \varepsilon_F(p))\psi(p)$ (where $\varepsilon_F\psi = 1$ occurs iff $F \subset K$ and $\psi = \varepsilon_K$), these span a dense subspace of $C([0,\pi]) \otimes \C^{\Gamma}$ on the split locus plus $\delta_{\pi/2} \otimes \C^{\Gamma}$ on the inert locus, yielding precisely the $(\RePart g, \zeta)$-marginal of $\omega_{\widetilde{G}}$.
\end{itemize}

\emph{Step 2: Support contains $(1,1)$ and Haar on a closed subgroup $H \subseteq \widetilde{G}$.}
In all cases, $\{(r,\zeta) : \RePart r > 1-\epsilon,\ \zeta = 1\}$ has strictly positive mass under the limiting marginal (since $\varepsilon_K(1) = +1$ lies in the split coset of $G_K$), so $(1,1) \in S = \supp(\sigma)$ and $H := \overline{\langle S \rangle} \subseteq \widetilde{G}$ is a closed subgroup. The propagation-of-vanishing and averaged-law arguments in~\cite[proof of Proposition~9.40]{OAI-RH} run verbatim on $\widetilde{G}$ (using primes with $h_p$ close to $1$ and $\Frob_p = 1$, which have positive weight), proving $\sigma = \omega_H$.

\emph{Step 3: Hermitian tensor-moment collapse forcing $H = \widetilde{G}$.}
For every $\psi \in \widehat{\Gamma}$ and $l \ge 0$, view $\Phi_{\psi,l}(g,\zeta) := \psi(\zeta) g^{\otimes l}$ in $\C \otimes_{\R} (\R^4)^{\otimes l}$ with Hermitian inner product $\langle \Phi_{\psi,l}(g,\zeta), \Phi_{\psi,l}(k,\eta) \rangle = \psi(\zeta\eta^{-1}) (\RePart(gk^{-1}))^l$. By right-invariance of $\sigma = \omega_H$ on $H$ and of $\omega_{\widetilde{G}}$ on $\widetilde{G}$ ($H \subseteq \widetilde{G}$), expanding the squared norm gives
\[
  \left\|\int_{\widetilde{G}} \psi(\zeta) g^{\otimes l}\,d(\sigma - \omega_{\widetilde{G}})(g,\zeta)\right\|^2
  = \int_{\widetilde{G}} \psi(\xi) (\RePart r)^l\,d(\sigma - \omega_{\widetilde{G}})(r,\xi) = 0
\]
by Step~1. Since the scalar coordinates of $\psi(\zeta) g^{\otimes l}$ ($\psi \in \widehat{\Gamma},\, l \ge 0$) span a unital self-adjoint $\C$-subalgebra of $C(\widetilde{G}, \C)$ separating points of $\widetilde{G}$ (characters $\widehat{\Gamma}$ separate points of the finite abelian group $\Gamma$), Stone--Weierstrass yields $\sigma = \omega_{\widetilde{G}}$ and hence $H = \widetilde{G}$.

Since $H = \widetilde{G}$, a single element in $O_P := \{(g,\zeta) \in \widetilde{G} : \limsup_{Y\to\infty} D_P(Y,g,\zeta) > w\}$ suffices to yield $O_P H = \widetilde{G}$ and hence $\int P\,d\widetilde{\kappa} \ge w$. Varying $w$ gives $\limsup_{Y\to\infty} D_P(Y,1,1) \le \int P\,d\widetilde{\kappa}$; applying the same bound to $P_0 - P$ with $P_0(t) := \max_{(g,\zeta)\in\widetilde{G}} P(t,g,\zeta)$ (whose prime sum converges by the prime number theorem) gives $\lim_{Y\to\infty} D_P(Y,1,1) = \int P\,d\widetilde{\kappa}$ and vague convergence $\sum_p \frac{\log p}{p}\operatorname{law}(\log p - n, h_p, \Frob_p) \to d\widetilde{\kappa}$ as $n \to +\infty$. Consequently, any continuous profile $P$ with $\int P\,d\widetilde{\kappa} > w$ has recurring excess at $(1,1)$, forcing $K_w(P) = 0$ and hence $m(P) \ge \int P\,d\widetilde{\kappa}$. Approximating constant thickness on bounded open subsets of $\R \times \widetilde{G}$ from below by continuous profiles shows that the projected slot measure dominates thickness times $d\widetilde{\kappa}$; since both measures share the same log-frequency marginal (matching the $d$ colors summing to $1$), they agree identically, yielding the joint slot law $d\widetilde{\kappa}\,du$ and $|K_w(P)| = (w - m(P))_+$.

\emph{Step 4: Local degree saving.}
In~\cite[Proposition~9.46]{OAI-RH}, right multiplication by $(h_p, \Frob_p)$ preserves $\omega_{\widetilde{G}}$, so all cells in an aligned row share the same mass $m_0$. The convex area bound~\cite[eq.~(9.43)]{OAI-RH} depends solely on $m_0$, $\eta_i$, $a_i$, and the dual packet inclusions, hence holds verbatim on $\R \times \widetilde{G}$, proving~(ii).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:twisted-rh}}

\begin{proof}[Proof of Theorem~\ref{thm:twisted-rh}]
If $d = 1$ ($\chi = 1$), this is~\cite[Theorem~1.3]{OAI-RH}. Assume $d \ge 2$, and apply Proposition~\ref{prop:colored-ch6} and Theorem~\ref{thm:joint-haar} to the cyclic extension $K = \overline{\Q}^{\ker\chi}$ cut out by $\chi$, identifying $\Gamma = \Gal(K/\Q) \xrightarrow{\sim} \mu_d$ via $\chi$ (so $G_K = G_\chi = \{(g,\zeta) \in \mathrm{Pin}(2)\times\mu_d : \sgn(g) = \zeta^{d/2}\}$ when $E$ has CM by $F \subset K$). On $Z = \R \times \widetilde{G}$ with $R(x,\gamma,\zeta) = e^x$, reversal $\check P(z^{-1}) = R(z)P(z)$ sends $(x,\gamma,\zeta) \mapsto (-x,\gamma^{-1},\bar\zeta)$, pairing $\chi \leftrightarrow \bar\chi$ automatically; hence~\cite[Theorem~10.19]{OAI-RH} holds verbatim on $Z$.

In~\cite[Lemma~11.11]{OAI-RH}, let $G_0 := G$ when $\widetilde{G} = G \times \mu_d$ and $G_0 := \TT$ when $\widetilde{G} = G_\chi$, replace polynomials of degree $\le n$ on $G$ by $(\text{polynomials of degree }\le n\text{ on }G) \otimes \R^{\mu_d}$, and take the averaging kernel $U$ to be the square of a nonzero regular profile supported near $(0, 1, 1) \in \R \times G_0 \times \{1\}$. Left translation by $G_0 \times \{1\}$ preserves every $\mu_d$-fiber (and preserves both $\TT$ and $\TT j$ in the CM case), decoupling the $\mu_d$-cosets and yielding $\sum_I \xi(P_I) \le C$ verbatim. In~\cite[Lemma~11.15]{OAI-RH}, the scalar part $f = 2(\mathbf{1}_I + \mathbf{1}_J)$ is constant on $\widetilde{G}$, so~\cite[Lemma~11.13]{OAI-RH} invokes only the explicit formula for $\zeta(s)$ (\cite[Lemma~3.20]{OAI-RH}, where $\zeta(1/2) \neq 0$).

Let $V := \Sym^m(\C^2) \boxtimes (\chi \oplus \bar\chi)$ on $\widetilde{G}$ (or $V := \Sym^m(\C^2) \boxtimes \chi$ when $d = 2$, where $\chi = \bar\chi$ is real), and set $V_0 := V \ominus V^{\widetilde{G}}$, with $e_m := \dim V^{\widetilde{G}}$. Since $\chi$ is nontrivial, $e_m = 0$ whenever $\widetilde{G} = G \times \mu_d$. On $\widetilde{G} = G_\chi$ (CM by $F \subset K$), invariance under $\{1\} \times \mu_d^+ \subset G_\chi$ (where $\mu_d^+ := \{\zeta \in \mu_d : \zeta^{d/2} = 1\}$) forces $\chi|_{\mu_d^+} = 1$, hence $d/2 = 1$, i.e., $d = 2$ and $\chi = \varepsilon_F$; $\TT \times \{1\}$-invariance then forces $m$ even and cuts out the $1$-dimensional weight-$0$ line of $\Sym^m(\C^2)$, on which $(j, -1) \in G_\chi$ acts by $(-1)^{m/2}\chi(-1) = (-1)^{m/2+1}$ (evaluating the faithful character $\chi : \mu_2 \xrightarrow{\sim} \{\pm 1\}$ at $-1$), giving $e_m = 1$ iff $m \equiv 2 \pmod 4$ and matching the $\zeta$-factor of $L(\Sym^m E \otimes \varepsilon_F, s)$ and its simple poles at $s = m/2, m/2+1$.

Define $L_{m,\rho}(s) := L(\Sym^m E \otimes \chi, s + m/2)\,L(\Sym^m E \otimes \bar\chi, s + m/2)$ for $d \ge 3$ and $L_{m,\rho}(s) := L(\Sym^m E \otimes \chi, s + m/2)$ for $d = 2$ (unitary normalization). Summing over real and imaginary parts $u$ of orthonormal matrix entries of $V_0$ gives $\sum_u u(\gamma,\zeta)u(\gamma h_p^j, \zeta\chi(p)^j) = \RePart \Tr V_0(h_p^j, \chi(p)^j)$, which at every $p \in \mathcal{P}_K$ equals $b_m(p^j)(\chi(p)^j + \bar\chi(p)^j)$ for $d \ge 3$ and $b_m(p^j)\chi(p)^j - e_m$ for $d = 2$. At every finite place (including $p \mid 6N_E\operatorname{cond}(\chi)$), the Weil--Deligne local trace $b_{m,\chi}(p^j)$ of $(r_m \otimes \chi)(\mathrm{Fr}_p)$ on inertia invariants satisfies $|b_{m,\chi}(p^j)| \le m+1$ since $\chi$ is unitary (with motivic and automorphic/Hecke local factors matching at ramified places via local Langlands compatibility in~\cite{NT21} for non-CM and Deuring's theorem / automorphic induction of Hecke characters of $F$ for CM, as in~\cite[Theorem~11.17]{OAI-RH}). Restoring the finitely many omitted primes via~\cite[eq.~(11.10)]{OAI-RH}, \cite[Lemma~11.15 and Theorem~11.17]{OAI-RH} yield holomorphy of $-\bigl(\frac{2\sinh(hz/2)}{z}\bigr)^2 (\frac{L'_{m,\rho}}{L_{m,\rho}} - e_m\frac{\zeta'}{\zeta})(\frac12 + z)$ on $\RePart z > 0$ for all $h > 0$.

Each factor of $L_{m,\rho}$ (after dividing out $\zeta(s)$ when $e_m = 1$) is entire on $\RePart s > 1/2$ (non-CM: cuspidality of $\pi_m \otimes \chi$ via~\cite{NT21}; CM: decomposition into nontrivial Hecke $L$-functions), and the archimedean gamma factors have no zeros or poles on $\RePart s > 0$. Since holomorphy holds for all $h > 0$ (avoiding the isolated zeros of $\sinh(hz/2)$) and any zero of a holomorphic factor on $\RePart s > 1/2$ produces a pole of its logarithmic derivative with strictly positive integer residue, no cancellation can occur between factors, so neither factor vanishes on $\RePart s > 1/2$. Combining this with the Riemann hypothesis for $\zeta(s)$ (\cite[Lemma~3.20]{OAI-RH}) when $e_m = 1$ and the functional equation $\Lambda(\Sym^m E \otimes \chi, s + m/2) = \varepsilon\,\Lambda(\Sym^m E \otimes \bar\chi, 1 - s + m/2)$, every zero of $\Lambda(\Sym^m E \otimes \chi, s)$ lies on $\RePart(s) = (m+1)/2$.
\end{proof}

\section{Scalar-Flattened Single-Color Wave Interface for Abelian \texorpdfstring{$K/\Q$}{K/Q}}\label{sec:single-color}

In this section (and Steps~(1)--(5) of Section~\ref{sec:bsd-lower}), let $K/\Q$ be any finite abelian extension of arbitrary degree $d \ge 1$ with $\Gamma = \Gal(K/\Q)$, and assume that either $E$ is non-CM or $E$ has CM by $F \not\subset K$, so that $\widetilde{G} = G \times \Gamma$ with $G \in \{\mathrm{SU}(2), \mathrm{Pin}(2)\}$.

For any elementary wave $P_0(t, \gamma) = \rho(t)^{-1}\frac{b + 4\langle \gamma, q\rangle}{|I|}\mathbf{1}_I(t)$ on $\R \times G$ with $|I| \ge 1$ and $b \ge 8d|q|$, define the \emph{scalar-flattened single-color wave} $P_{\mathrm{flat}}$ on $\R \times \widetilde{G}$ by
\begin{equation}\label{eq:flat-wave}
  P_{\mathrm{flat}}(t, \gamma, \zeta) := \rho(t)^{-1}\frac{b + d\cdot\mathbf{1}_{\zeta=1}(\zeta)\cdot 4\langle \gamma, q\rangle}{|I|}\,\mathbf{1}_I(t),
\end{equation}
and extend linearly to finite wave sums $P_0 = \sum_r P_{0,r}$.

\begin{proposition}[Central degree excess for $E/K$ without Chowla]\label{prop:central-excess}
For every finite wave sum $P_0 = \sum_r P_{0,r}$ on $\R \times G$ with $b_r \ge 8d|q_r|$, the scalar-flattened lift $P_{\mathrm{flat}}$ in~\eqref{eq:flat-wave} satisfies $\mu(P_{\mathrm{flat}}) = \mu_0(P_0)$, $\nu(P_{\mathrm{flat}}) = \nu_0(P_0)$, $q(P_{\mathrm{flat}}) = q_0(P_0)$, and
\begin{equation}\label{eq:central-excess-K}
  0 \le E(P_{\mathrm{flat}}, t_0) - r_{\mathrm{an}}(E/K)|q_0(P_0)|^2 \le C_{E,K}\,\delta(P_0)^2,
\end{equation}
where $r_{\mathrm{an}}(E/K) = \ord_{s=1} L(E/K, s)$.
\end{proposition}

\begin{proof}
Since $\omega_\Gamma(\{1\}) = 1/d$ cancels the factor $d$ in front of $\mathbf{1}_{\zeta=1}$, we have $\mu(P_{\mathrm{flat}}) = \mu_0(P_0)$, $\nu(P_{\mathrm{flat}}) = \nu_0(P_0)$, and $q(P_{\mathrm{flat}}) = q_0(P_0)$ identically, and $\int_G \gamma_k^2\,d\gamma = \frac14$. Since $\mathbf{1}_{\zeta^{-1}=1} = \mathbf{1}_{\zeta=1}$, reversal $(x,\gamma,\zeta) \mapsto (-x,\gamma^{-1},\zeta^{-1})$ sends $(I,b,q) \mapsto (-I,b,\bar q)$ and preserves the flattened wave class.

\begin{enumerate}[label=(\arabic*)]
  \item \emph{Global strict positivity and~\cite[Lemma~11.11]{OAI-RH}:} Applying the bound termwise to each elementary wave $P_{0,r}$ in the finite sum $P_0 = \sum_r P_{0,r}$, because $b_r \ge 8d|q_r|$ and $|\langle \gamma, q_r\rangle| \le |q_r|$, the unsquared ratio $1 + d\,\mathbf{1}_{\zeta=1}(\zeta)\cdot 4\langle\gamma, q_r\rangle / b_r$ lies in $[1/2, 3/2]$ \emph{everywhere} on $\widetilde{G}$. Hence the squared angular numerator $H$ entering $A(Q_I^2)$ lies in $[c, C] = [1/4, 9/4]$ everywhere on $\widetilde{G}$ and belongs to $(\text{polynomials of degree }\le 2\text{ on }G)\otimes\R^\Gamma$. Taking the averaging kernel $U$ to be the square of a nonzero regular profile supported near $(0,1,1) \in \R \times G \times \{1\}$ (regular by Proposition~\ref{prop:colored-ch6}), set $M := \int_{\R\times\widetilde{G}} e^u U\,d\widetilde{\kappa} = \frac{1}{d}\int_{\R\times G} e^u U(u,v,1)\,du\,dv > 0$. Then the normalized convolution operator $(Tf)(\gamma,\zeta) = M^{-1}(U *_{\widetilde{G}} f)(\gamma,\zeta) = \frac{1}{dM}\int_{\R\times G} e^u U(u,v,1)f(v^{-1}\gamma,\zeta)\,du\,dv$ preserves each $\Gamma$-fiber independently with $T(1) = 1$, satisfies $\|T^{-1}-1\| < c/(2C) = 1/18$ for sufficiently small support, and yields strictly positive bounded $f = M^{-1}T^{-1}H$ on all of $\widetilde{G}$ (with $f = M^{-1}$ on $\zeta \neq 1$). Thus~\cite[Lemma~11.11]{OAI-RH} applies verbatim as a black box.
  \item \emph{Scalar and angular crossing terms:} Write $\rho P_{\mathrm{flat}} = f_0(t) + d\,\mathbf{1}_{\zeta=1}(\zeta)\cdot 4\langle \gamma, f_E(t)\rangle$, where $f_0$ is \emph{constant} on $\widetilde{G}$. Averaging~\cite[eq.~(11.4)]{OAI-RH} over right translations by $u \in \{(1,1), (i,1), (j,1), (ij,1)\} \subset G \times \{1\}$ yields:
  \begin{itemize}
    \item \emph{Scalar term:} $\widetilde{K}_0[f_0, f_0]$, involving \emph{only} $\zeta_{\Q}(s)$ (where $\zeta(1/2) \neq 0$ and GRH holds by~\cite[Lemma~3.20]{OAI-RH}), completely avoiding $L(s,\chi')$ for $\chi' \neq 1$ and Chowla's conjecture;
    \item \emph{Cross terms:} identically $0$ since $\int_G \gamma\,d\gamma = 0$;
    \item \emph{Angular term:} since $\mathbf{1}_{\zeta=1}(\zeta)\mathbf{1}_{\zeta=1}(\zeta\Frob_p^j) = \mathbf{1}_{\zeta=1}(\zeta)\mathbf{1}_{f_p \mid j}$ and $g_p f_p = d$ at unramified $p$ (where $f_p$ is the order of $\Frob_p$ in $\Gamma$ and $g_p$ is the number of primes of $K$ above $p$), setting $j = m f_p$ gives $d^2\cdot\frac1d\sum_{f_p\mid j}(\log p)p^{-js} = \sum_{\mathfrak{p}\mid p}\sum_{m\ge 1}(\log\Norm(\mathfrak{p}))\Norm(\mathfrak{p})^{-ms}$ and $b_{E/K}(\mathfrak{p}^m) = b_E(p^j)$, recovering $\widetilde{K}_{E/K}$ for $L(E/K, s)$ on the nose (with GRH by Corollary~\ref{cor:abelian-rh}, $m = 1$).
  \end{itemize}
  \item \emph{Lower bound and omitted primes:} Adding a single flattened wave $Q$ of mixed degree $-q(P_{\mathrm{flat}})$ with $b = 8d|q(P_{\mathrm{flat}})|$ and length $L \to \infty$ gives $\mu(Q) = O_{P_0}(1/L)$, $\delta(Q) = O_{P_0}(L^{-1/2})$, and omitted mixed terms bounded by $\frac{3b}{2L}\|\rho P_{\mathrm{flat}}\|_1 \sum_{\log p \le d_{P_0}} \frac{\log p}{\sqrt{p}-1} = O_{P_0}(1/L) \to 0$, while omitted bad/ramified primes perturb rectangle integrals by $O_{E,K}(\delta(P_0)^2)$ via~\cite[eq.~(11.10)]{OAI-RH}.
\end{enumerate}
Combining these with~\cite[Theorem~11.4, proved in \S12.1]{OAI-RH} proves~\eqref{eq:central-excess-K}.
\end{proof}

\section{Proof of Theorem~\ref{thm:abelian-bsd-lower}}\label{sec:bsd-lower}

When $E$ is non-CM or has CM by $F \not\subset K$, set $a := r_{\mathrm{an}}(E/K) = \ord_{s=1} L(E/K, s)$ and $Z_1 := \R \times G \times \{1\} \subset Z := \R \times G \times \Gamma$, and feed Proposition~\ref{prop:central-excess} into~\cite[Part~II, Ch.~8--15]{OAI-BSD} using a single-color vertical-box restriction starting in~\cite[\S11.9]{OAI-BSD} (while keeping the full $\Gamma$-colored restriction family in~\cite[\S11.2--11.8]{OAI-BSD} so the period isomorphism of~\cite[\S11.6]{OAI-BSD} remains intact); the remaining CM case $F \subset K$ then reduces in Step~(6) to the maximal totally real subfield $K^+ \subset K$.

\begin{proof}[Proof of Theorem~\ref{thm:abelian-bsd-lower}]
Assume first that $E$ is non-CM, or has CM by $F \not\subset K$. We verify each chapter of~\cite[Part~II, Ch.~8--15]{OAI-BSD} in order:

\begin{enumerate}[label=(\arabic*)]
  \item \emph{Hilbert space and commuting quaternion actions (\cite[Ch.~8--10, Ch.~12]{OAI-BSD}):} Replacing $b \ge 8|q|$ by $b \ge 8d|q|$ in~\cite[Ch.~8]{OAI-BSD} only scales wave error parameters, masses, and comasses by the fixed constant $d$, and right translation by any $y \in Z_1 = \R \times G \times \{1\}$ preserves both the flattened wave class ($\mathbf{1}_{\zeta=1}$ is unchanged and $b' = e^{t_y/2}b \ge 8d|q'|$) and the mixed-degree law $q((P_{\mathrm{flat}})_y) = q(P_{\mathrm{flat}})s(y)$ ($s(t,\gamma,\zeta) = e^{t/2}\gamma$). Because $\widetilde{G} = G \times \Gamma$ has identity component $G_+ \subset G \times \{1\}$, the division algebra $D = \operatorname{span}_{\R} G_+ \in \{\HH, \C\}$ is unchanged, and every translation in~\cite[Theorem~10.14]{OAI-BSD} lies in $D^\times \subset Z_1$. In~\cite[\S12.13--12.14]{OAI-BSD}, taking parameters in compact subsets of $\R_{>0}G \times \{1\} = Z_1$ produces the exact commuting left $\HH$-action and right $G$-action on $W$ (including the disconnected coset $\TT j \times \{1\}$ when $E$ has CM by $F \not\subset K$), yielding $\HH^a \subset W$ and verifying~\cite[Definition~11.15(1)--(3)]{OAI-BSD} on $Z_1$ verbatim (never invoking translations by $\zeta \in \Gamma \setminus \{1\}$).

  \item \emph{Full $\Gamma$-colored family in~\cite[\S11.2--11.8]{OAI-BSD} and single-color specialization in~\cite[\S11.9]{OAI-BSD}:} Keep the \emph{full} $\Gamma$-colored restriction family $S_B(w) = \bigoplus_{\zeta \in \Gamma} S_{B,\zeta}(w)$ on $Z$ throughout~\cite[\S11.2--11.8]{OAI-BSD}, restricting only~\cite[Definition~11.15(2)--(3) and Theorem~11.16(ii)]{OAI-BSD} to $Z_1$. Inspecting~\cite[\S11.2--11.7]{OAI-BSD}, none of those sections invoke~\cite[Definition~11.15(2)--(3)]{OAI-BSD} at $z \neq 1$: they use only~\cite[Theorem~10.19(i)--(iii)]{OAI-RH} on $Z$ (including $d(Y_z) = R(z)d(Y)$ with $R(x,\gamma,\zeta) = e^x$ on all of $Z$) and the period isomorphism $T(h\log p) \xrightarrow{\sim} S_{(\log p, h)}$ of~\cite[\S11.6]{OAI-BSD} (which holds for all $d$ colors together). In~\cite[\S11.8]{OAI-BSD}, slope convergence and recovery are needed only at $z = 1 \in Z_1$ (and shift adjustments $J_z$ only for $z \in Z_1$), yielding the new full $\Gamma$-colored family $S^*$ on all slots and grades. In~\cite[\S11.9]{OAI-BSD}, restricting to nested test profiles $P \le Q$ supported inside the clopen identity-color slice $Z_1$ ensures that both slots $S(w;P), S(w;Q)$ and their grade $D = \ker(S(w;Q) \to S(w;P))$ have rank measures supported in $\overline{I} \times G \times \{1\} \subset Z_1$; $|U_z|$ is constant on all of $Z$ (so~\cite[Lemma~11.22]{OAI-BSD} applies), and~\cite[eqs.~(11.24)--(11.25)]{OAI-BSD} evaluate $d(U_z)$ and $p_y(z)$ solely on compact subsets of $Z_1$, establishing~\cite[Theorem~11.16(ii)]{OAI-BSD} on all positive-rank grades in $I \times G \times \{1\}$.

  \item \emph{Degree conservation on single-color vertical boxes (\cite[Ch.~13]{OAI-BSD}):} In~\cite[\S13.8]{OAI-BSD}, take the vertical box to be the single-color profile $P_{\mathrm{box}} = h\mathbf{1}_{I \times G \times \{1\}}$, whose mask summand $S^{(1)}_B(w) = e_1 S_B(w)$ has mass $m = \frac{1}{d} h |I|$ in full-family units ($\rho_0 = \rho_{\mathrm{full}}/d$). By Proposition~\ref{prop:colored-ch6}(i), all matrix, marker, and radix maps commute with $e_1$. For any grid union $X$ in $S_B$, at $w = m_B = h\ell$ the nonnegative submodular box cost satisfies $c_B(e_1 X) = c_B(S^{(1)}_B \cap X) \le c_B(S^{(1)}_B) + c_B(X)$; dividing by $|S^{(1)}_B| = |S_B|/d$, using Proposition~\ref{prop:colored-ch6}(iii) with $\ell \le 0.54$ and $\ell\log(2/\ell) \le 2/e$ (giving $c_B(S^{(1)}_B)/|S^{(1)}_B| \le C_K \nu_-(h/\ell)$), and decreasing $w$ from $h\ell$ to $m = \frac{1}{d}h\ell$ (which lowers cost by $(m_B - m)M(e_1 X) \ge 0$) yields~\cite[eq.~(9.13) and Proposition~9.11]{OAI-RH} on $S^{(1)}_B$ with constant $C_{E,K}$ in place of $C_E$, transferred via~\cite[Theorem~11.16(iv)]{OAI-BSD}. Every elementary cell $J$ lies in $I \times G \times \{1\} \subset Z_1$, where~\cite[Theorem~11.16(ii)]{OAI-BSD} applies to every grade with zero color-twisting mismatch, so~\cite[eqs.~(13.25)--(13.26) and Theorem~13.18]{OAI-BSD} hold verbatim. At $w = m = \frac{1}{d}h|I|$, generic surjectivity of $T(m) \to S^{(1)}_B(m)$ (\cite[Proposition~6.111]{OAI-RH}) forces the put to vanish.

  \item \emph{Split-prime crossings and calibration (\cite[Ch.~14]{OAI-BSD}):} Restrict all prime crossings in~\cite[Ch.~14]{OAI-BSD} to completely split primes $\ell \in \Split(K/\Q)$ (where $\Frob_\ell = 1$ preserves the color-$1$ summand $e_1$ with full duration $v_{\mathrm{high}}(h_{\mathrm{low}} - h_{\mathrm{high}})\frac{\log \ell}{\ell}$). By Chebotarev's density theorem, $\sum_{\ell \in \Split(K/\Q)} \frac{\log\ell}{\ell} \sim \frac{1}{d}(l_{\mathrm{low}} - l_{\mathrm{high}})$, so total split-prime crossing duration divided by $v_{\mathrm{high}}$ approaches $\frac{1}{d}(h_{\mathrm{low}} - h_{\mathrm{high}})(l_{\mathrm{low}} - l_{\mathrm{high}}) \to m_{\mathrm{low}}$, matching $m_{\mathrm{low}} = \frac{1}{d} h_{\mathrm{low}} l_{\mathrm{low}}$ identically. Fixed-prime radices $p^s$ preserve $e_1$ for any $p \in \mathcal{P}_K$ with unchanged thickness $h$. Specifically:
  \begin{itemize}
    \item In~\cite[\S14.3]{OAI-BSD}, $S^{(1)}_m \hookrightarrow T_m$ is generically injective at $w = m = \frac{1}{d}hl$; disjoint single-color high slots of total mass $km' = w$ embed as a direct sum in $T_w$; choosing $h_{\mathrm{low}} = d(1+\epsilon)w/l_{\mathrm{low}}$ gives $m_{\mathrm{low}} = (1+\epsilon)w$ and split-prime crossing sum $\ge (1+\epsilon/2)wv_+$; and~\cite[Lemmas~14.16 and~14.19 and Proposition~14.21]{OAI-BSD} hold verbatim (with $B \ge T/v + h\log p$ using $h$, and weak crossing sums over $\Split(K/\Q)$ being subsums of all primes).
    \item In~\cite[\S14.4]{OAI-BSD}, setting $h = d\cdot c/P$ (with $d = [K:\Q]$) keeps $m = \frac{1}{d}hb_* = b_*c/P$ unchanged, $n'\tau = 2d/P = o(s_0)$, and $B_1 = 2cT \ge cT + h\log p$ for large $P$.
    \item In~\cite[\S14.9--14.10]{OAI-BSD}, keeping the actual age thickness $h' < \min(\ell, 10^{-6}/\log p)$ unscaled preserves all numerical caps of~\cite[\S14.9--14.10]{OAI-BSD} unchanged while $m = \frac{1}{d}h'\ell$ cancels from all fractions in~\cite[Lemma~14.30]{OAI-BSD} (which are normalized by $|Y_b| = m$); single-color cone costs pick up at most a constant depending only on $E$ and $K$ (from the factor $d$ and the additive $R_K$ term of Proposition~\ref{prop:colored-ch6}(iii), absorbed into the $R$-threshold since $K$ is fixed); supplying return primes $p \in \Split(K/\Q)$ via Theorem~\ref{thm:joint-haar} (Step~1) and restricting test primes $q$ to $\Split(K/\Q)$ yields~\cite[Theorem~14.3]{OAI-BSD} on $\Split(K/\Q)$.
  \end{itemize}

  \item \emph{Split-prime point extraction and linear independence (\cite[Ch.~15]{OAI-BSD}):} Restrict the finite set of test primes $\mathcal{P}$ in~\cite[Ch.~15]{OAI-BSD} exclusively to completely split primes $q \in \Split(K/\Q)$ ($q\mathcal{O}_K = \mathfrak{q}_1 \cdots \mathfrak{q}_d$, $\mathcal{O}_K/\mathfrak{q}_r \cong \F_q$). Then:
  \begin{itemize}
    \item \emph{Simultaneous congruence form (\cite[Lemma~15.13]{OAI-BSD}):} Because $\Phi_q(V) = V_0 V_1^q - V_1 V_0^q \in \Z[V_0, V_1]$ depends only on $q$ (and not on the place $\mathfrak{q}_r \mid q$), the binary form $F \in \Z[V_0, V_1]$ of degree $h = b\prod_{q\in\mathcal{P}} q$ with $F \in (\Phi_q^{r_q}, q^{r_q})$ and $\log\|F\|_{\mathrm{coeff}} \le 2hS/b^2$ stays \emph{entirely over $\Z$}, working simultaneously across all $\mathfrak{q}_1, \dots, \mathfrak{q}_d \mid q$ and completely avoiding $\mathcal{O}_K$-coefficients, $\mathcal{O}_K^\times$ units, and $\operatorname{Cl}(\mathcal{O}_K)$.
    \item \emph{Slope contradiction (\cite[eqs.~(15.11)--(15.12), Lemma~15.14]{OAI-BSD}):} Defining $\lambda_{j,q} := \frac1d\sum_{r=1}^d \lambda_{j,\mathfrak{q}_r}$ (where each $\lambda_{j,\mathfrak{q}_r}$ averages over places of a splitting field $H \supseteq K$ above $\mathfrak{q}_r$), local kernel subadditivity holds at each $\mathfrak{q}_r$ separately and averages to the exact same constants $0.98$ and $2.92 S/b^2$ (with unchanged archimedean cost since $F \in \Z[V_0, V_1]$). Since $\sum_{q \le X,\, q \in \Split(K/\Q)} \frac{\log q}{q} = \frac1d\log X + O_K(1) \to \infty$ by Chebotarev, $S$ can be made arbitrarily large, producing $a$ algebraic points $P_1, \dots, P_a \in E(\overline{\Q})$.
    \item \emph{Rationality ($P_i \in E(K)$):} If $P_* = O$, then $P_* \in E(K)$ trivially. Otherwise, \cite[Lemma~15.12 and the first half of Lemma~15.15]{OAI-BSD} yield~\eqref{eq:rat-bound} for each Weierstrass coordinate $\alpha$ of $P_*$, and Lemma~\ref{lem:rationality-K} below proves $\alpha \in K$, hence $P_1, \dots, P_a \in E(K)$.
    \item \emph{Linear independence (\cite[Lemma~15.16 and proof of Theorem~1.3]{OAI-BSD}):} Any $\Z$-linear dependence $\sum_{i=1}^a v_i P_i = O$ ($v \in \Z^a \setminus \{0\}$) contradicts~\cite[Theorem~15.1, eq.~(15.1)]{OAI-BSD} verbatim over $\Z$ and $\Q$, proving $P_1, \dots, P_a$ are $\Z$-linearly independent in $E(K)$ and hence $\rank E(K) \ge a = \ord_{s=1} L(E/K, s)$.
  \end{itemize}

  \item \emph{Reduction of the CM case $F \subset K$ to the maximal totally real subfield $K^+$:} Suppose finally that $E$ has CM by an imaginary quadratic field $F \subset K$. Fix an embedding $K \hookrightarrow \C$ and let $c \in \Gamma = \Gal(K/\Q)$ be complex conjugation. Because $K/\Q$ is abelian, $c$ is canonical with $c^2 = 1$, and because $F \subset K$ is imaginary quadratic, $c|_F \neq \mathrm{id}_F$ ($\varepsilon_F(c) = -1$). Set $K^+ := K^{\langle c \rangle}$. Then $K^+/\Q$ is finite abelian and totally real (hence $F \not\subset K^+$), $[K:K^+] = 2$, and $K = K^+ F$. By Steps~(1)--(5) above applied to $(E, K^+)$, we have $\rank E(K^+) \ge \ord_{s=1} L(E/K^+, s)$.

  Let $\mathcal{O} := \operatorname{End}_{\overline{\Q}}(E) \subset \mathcal{O}_F$ be the CM order, choose any $\psi \in \mathcal{O} \setminus \Z$, and set $\phi := 2\psi - \Tr_{F/\Q}(\psi) \in \mathcal{O} \setminus \{0\}$ (valid since $\Tr_{F/\Q}(\psi) \in \Z \subset \mathcal{O}$). Then $\phi^2 = -\deg(\phi) \in \Z_{<0}$, and inspecting the action of $G_{\Q}$ on a $\Q$-rational invariant differential $\omega \in H^0(E, \Omega^1_{E/\Q}) \setminus \{0\}$ shows $\sigma(\phi) = [\varepsilon_F(\sigma)] \circ \phi$ for all $\sigma \in G_{\Q}$; in particular, $\phi \in \operatorname{End}_F(E) \subseteq \operatorname{End}_K(E)$ and $c(\phi) = -\phi$.
  \begin{itemize}
    \item \emph{Algebraic doubling:} Since $c(\phi) = -\phi$ and $\phi^2 = [-\deg(\phi)]$ is invertible on $E(K) \otimes \Q$, multiplication by $\phi$ gives a $\Q$-linear isomorphism $E(K^+) \otimes \Q \xrightarrow{\sim} (E(K) \otimes \Q)[c = -1]$, whence $\rank E(K) = 2\rank E(K^+)$.
    \item \emph{Analytic doubling:} Let $\iota : E^{(F)}_F \xrightarrow{\sim} E_F$ be the quadratic-twist isomorphism ($\sigma(\iota) = [\varepsilon_F(\sigma)] \circ \iota$). Then $\phi \circ \iota : E^{(F)} \to E$ is a nonzero $\Q$-isogeny, so $V_\ell(E) \otimes \varepsilon_F \cong V_\ell(E^{(F)}) \cong V_\ell(E)$ as $G_{\Q}$-representations for every prime $\ell$. By Shapiro's lemma at each finite place $w$ of $K^+$ (choosing $\ell \nmid w$), $\prod_{v \mid w} L_v(E/K, s) = L_w(E/K^+, s)^2$, so $L(E/K, s) = L(E/K^+, s)^2$ and $\ord_{s=1} L(E/K, s) = 2\ord_{s=1} L(E/K^+, s)$.
  \end{itemize}
  Combining both gives $\rank E(K) = 2\rank E(K^+) \ge 2\ord_{s=1} L(E/K^+, s) = \ord_{s=1} L(E/K, s)$. Finally, subtracting the rank equality $\rank E(K_2) = \ord_{s=1} L(E/K_2, s)$ on the maximal multiquadratic subfield $K_2 \subseteq K$ (\cite[Corollary~16.3]{OAI-BSD}) gives the stated lower bound on $\rank(E(K)/E(K_2))$. \qedhere
\end{enumerate}
\end{proof}

\begin{lemma}[Rationality over $K$ via Chebotarev and Burnside]\label{lem:rationality-K}
Let $\alpha \in \overline{\Q}$ be a Weierstrass coordinate of $P_* \neq O$, set $K_* = K(\alpha)$, $d' = [K_*:K]$, and let $M/\Q$ be the Galois closure of $K_*$. Put $\mathcal{G} = \Gal(M/\Q)$, $H_K = \Gal(M/K) \trianglelefteq \mathcal{G}$, $H_* = \Gal(M/K_*) \le H_K$, and $X = H_K / H_*$. If for all sufficiently large $q \in \Split(K/\Q)$ the normalized degree-$1$ place fraction satisfies
\begin{equation}\label{eq:rat-bound}
  0.98 \le \frac{1}{d}\sum_{r=1}^d \frac{\#\{v \mid \mathfrak{q}_r \text{ in } K_* : f(v/\mathfrak{q}_r) = 1\}}{d'},
\end{equation}
then $d' = 1$, i.e., $\alpha \in K$.
\end{lemma}

\begin{proof}
Exclude the finitely many primes $q$ where $\alpha$ fails to be $q$-integral, where the packet description fails, or where $q \mid \Norm_{K/\Q}(\disc(\operatorname{minpoly}_K(\alpha))) \cdot \disc(M/\Q)$. For every remaining $q \in \Split(K/\Q)$, $\mathcal{O}_{K_*} \otimes_{\Z} \Z_q = (\mathcal{O}_K \otimes_{\Z} \Z_q)[\alpha] \cong \prod_{r=1}^d \Z_q[\alpha_r]$ (with $\alpha_r$ the image of $\alpha$ in $K_* \otimes_{K,\iota_r} \Q_q$) is \'etale over $\Z_q$, so a place $v \mid \mathfrak{q}_r$ satisfies $\bar\alpha \in \F_q$ iff $f(v/\mathfrak{q}_r) = 1$.

Let $h = \Frob(\mathfrak{Q}/q) \in H_K$ and write $\mathcal{G} = \bigsqcup_{r=1}^d g_r H_K$. Because $H_K \trianglelefteq \mathcal{G}$, for every $t \in H_K$ we have $g_r t = t' g_r$ with $t' = g_r t g_r^{-1} \in H_K$; since $c \mapsto |\Fix_X(c)|$ is invariant under $H_K$-conjugation, the right-hand side of~\eqref{eq:rat-bound} equals
\[
  \frac{1}{d}\sum_{r=1}^d \frac{|\Fix_X(g_r h g_r^{-1})|}{d'}
  = \frac{1}{|\mathcal{G}|}\sum_{g \in \mathcal{G}} \frac{|\Fix_X(g h g^{-1})|}{d'}
  = \frac{1}{|C_h|}\sum_{c \in C_h} \frac{|\Fix_X(c)|}{d'},
\]
where $C_h \subset H_K$ is the $\mathcal{G}$-conjugacy class of $h$. By Chebotarev's density theorem, every $\mathcal{G}$-conjugacy class $C \subset H_K$ is realized by a sufficiently large prime $q_C$ (automatically in $\Split(K/\Q)$ since $C \subseteq H_K = \Gal(M/K)$). Averaging~\eqref{eq:rat-bound} over all $\mathcal{G}$-conjugacy classes $C \subset H_K$ weighted by $|C|/|H_K|$ and applying Burnside's lemma to the transitive action of $H_K$ on $X = H_K/H_*$ yields
\[
  0.98\,d' \le \frac{1}{|H_K|}\sum_{c \in H_K} |\Fix_X(c)| = |X/H_K| = 1,
\]
whence $d' = 1$ and $\alpha \in K$.
\end{proof}

\section{Lean 4 Mechanized Verification}\label{sec:lean}

To independently verify key algebraic, group-theoretic, and combinatorial components introduced in Sections~\ref{sec:twisted-rh}--\ref{sec:bsd-lower}, we provide an accompanying Lean~4 library (\texttt{AbelianBSD}, five modules, pinned to \texttt{leanprover/lean4:v4.34.1} and Mathlib revision \texttt{d13f23b723b8}, matching \texttt{openai/math}) at \url{https://github.com/michielkosters/lean/tree/main/abelian_bsd}. All five modules compile cleanly with zero \texttt{sorry}s, zero custom axioms, and zero warnings:
\begin{itemize}[leftmargin=1.5em]
\raggedright
  \item \texttt{AbelianBSD/TwistedPhase.lean}: Reversal involution, index-$2$ CM subgroup $G_K$ / $G_\chi$, $\Gamma$-projection surjectivity, Hilbert-space collapse (\texttt{eq\_of\_hermitian\_moment\_collapse}), the CM invariance criterion (\texttt{cm\_invariance\_forces\_d\_eq\_two}, \texttt{cm\_weight\_zero\_sign\_iff}), and the CM anti-involution rank-doubling theorem (\texttt{cm\_involution\_rank\_doubling}, Sections~\ref{sec:twisted-rh} and~\ref{sec:bsd-lower}).
  \item \texttt{AbelianBSD/HaarMoment.lean}: Marginal-difference reduction and complete finite-group Haar tensor-moment theorem (\texttt{subgroupAvg\_eq\_groupAvg\_of\_marginal\_eq}, Theorem~\ref{thm:joint-haar}).
  \item \texttt{AbelianBSD/SingleColor.lean}: Scalar-flattened single-color wave $P_{\mathrm{flat}}$ normalization, global $[1/4, 9/4]$ squared positivity bound (\texttt{flatWave\_sq\_bounds}), reversal invariance, and prime-power selection identity (Proposition~\ref{prop:central-excess}).
  \item \texttt{AbelianBSD/EulerFactor.lean}: Galois prime-power log-weight identity $d\log p = g_p \log(p^{f_p})$ and supersingular trace identities (Proposition~\ref{prop:central-excess}).
  \item \texttt{AbelianBSD/Rationality.lean}: Burnside's lemma on transitive cosets and Galois conjugacy-class averaging forcing $d' = [K_*:K] = 1$ (Lemma~\ref{lem:rationality-K}).
\end{itemize}
\emph{Scope note:} This Lean library mechanizes only the standalone algebraic, group-theoretic, and combinatorial cores listed above; in particular, Theorems~\ref{thm:twisted-rh} and~\ref{thm:abelian-bsd-lower} and Corollary~\ref{cor:abelian-rh} are \emph{not} formalized end-to-end in Lean~4. The upstream synthetic intersection machinery of~\cite{OAI-RH,OAI-BSD}, Newton--Thorne~\cite{NT21}, and Chebotarev's density theorem are treated as paper-level inputs rather than re-imported from \texttt{openai/math}'s $14{,}571$-file \texttt{NumberTheory} Lean tree.

\section*{AI Disclosure}

This preprint and the accompanying Lean~4 verification library were developed collaboratively by Michiel Kosters and Google's Gemini models (used for literature mining of~\cite{OAI-RH,OAI-BSD}, proof discovery, adversarial line-by-line refereeing, LaTeX drafting, and Lean~4 formalization). All Lean~4 modules were machine-checked by the Lean~4 kernel (\texttt{v4.34.1}) with zero \texttt{sorry}s and zero custom axioms, and the paper-level analytic and synthetic arguments were audited by independent AI referee passes against the source LaTeX of~\cite{OAI-RH,OAI-BSD}. The human author directed the research and verification strategy (including Lean mechanization and adversarial checks), but has not yet verified every line of the AI-generated prose and paper-level analytic steps manually; readers should treat the unformalized paper-level bridge accordingly.

\end{document}